\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\ill}{\operatorname{ill}}
\DeclareMathOperator{\supp}{supp}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert_K}
\title{Illumination of several families of complex convex bodies}
\author{Working research draft}
\date{1 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine ordinary and fractional illumination numbers for complex
Hanner bodies and for bodies obtained as convex hulls of coordinate polydiscs indexed by the
maximal independent sets of an arbitrary finite simple graph.
The formulas are sums over coordinate supports. For Hanner bodies
we classify all equality cases in the ordinary and fractional
dimension bounds, including the sharp ordinary bound for
non-polydiscs. For graph bodies, fractional equality $2^n$ occurs
exactly when the graph is a disjoint union of isolated vertices and
edges; a vertex of degree at least two gives the strict bound
$3\cdot2^{n-2}$.
We also prove the fractional bound $2^n$ for bodies defined by
nondecreasing submodular constraints on coordinate moduli.
For finite systems of positive weighted inequalities satisfying an
explicit condition on tight sets, we obtain the same fractional
bound and an ordinary bound of $(2+o(1))n\log n\,2^n$, together
with an explicit estimate in every dimension. This includes bounded
systems on laminar families with arbitrary positive coefficients.
We conclude with a conjectural classification of fractional equality
for normalized complex $1$-unconditional bodies.
\end{abstract}

\noindent\textit{Draft status.} The proofs included here have been
checked internally; external review and literature priority remain
outstanding. The final equality classification is explicitly a
conjecture and is not used in any proof. The present literature audit
does not certify priority for the results.

\section{Introduction}\label{sec:introduction}

A direction illuminates a boundary point of a convex body if a
positive displacement in that direction enters the interior.
The ordinary illumination number $\ill(K)$ is the least number of
directions illuminating all boundary points. Fractional illumination
replaces a finite family by a measure on directions, requiring mass
at least one of illuminating directions at each boundary point;
the infimum of its total mass is $\ill^*(K)$.
All bodies in this paper are considered in their underlying real
vector spaces. Complex $1$-unconditionality means invariance under
independent coordinate rotations.

Nasz\'odi introduced fractional illumination using measures of finite
support~\cite[Definition~1]{Naszodi}. We use the Borel-measure
formulation of Rotem, Schejter, and Slomka~\cite[Section~1.2]{RSS}.
Their complex illumination conjectures~\cite[Conjectures~1.1--1.2]{RSS}
motivate the bounds considered here. The ordinary and fractional
polydisc values are published results~\cite[Theorems~1.3--1.4]{RSS};
the formulas below extend these values to specified families.
The non-polydisc fractional equality examples also require a change
to the equality clause of their fractional conjecture, as explained
after Corollary~\ref{cor:hanner-equality}.

We first study complex Hanner bodies, constructed from the complex
unit disc by Cartesian products and $\ell_1$ sums on disjoint
coordinate blocks. If $\mathcal S(H)$ consists of the distinct
supports of their extreme points, put
$F_H(t)=\sum_{S\in\mathcal S(H)}t^{|S|}$.
Theorem~\ref{thm:hanner-formulas} proves
\[
 \ill(H)=2F_H(2)-F_H(1),\qquad \ill^*(H)=F_H(2).
\]
The support polynomial multiplies under products and adds under
$\ell_1$ sums. Corollary~\ref{cor:hanner-equality} gives the
ordinary and fractional dimension bounds and all their equality
cases within the recursively defined class. In particular, the
polydisc uniquely attains the ordinary maximum $2^{n+1}-1$, while
fractional equality $2^n$ holds precisely for coordinate permutations
of $\mathbb D^p\times B^r$, where $p+2r=n$ and
$B=\{(z,w):|z|+|w|\le1\}$. Among non-polydiscs the sharp ordinary
bound is $2^{n+1}-2$, attained precisely by
$\mathbb D^{n-2}\times B$ up to coordinate permutation.

The Hanner formulas are special cases of the graph formula below, as shown
in Remark~\ref{rem:hanner-graph-relation}.

Next, for a graph $G$ on $[n]$ with maximal independent sets
$\mathcal M(G)$, define
$K_G=\operatorname{conv}\bigcup_{S\in\mathcal M(G)}\mathbb D^S$.
Theorem~\ref{thm:graph-formulas} gives
\[
 \ill(K_G)=\sum_{S\in\mathcal M(G)}(2^{|S|+1}-1),
 \qquad \ill^*(K_G)=\sum_{S\in\mathcal M(G)}2^{|S|}.
\]
An edge between two distinct maximal supports prevents a direction
from illuminating points on both associated tori. This makes their
contributions additive. A weighted count of maximal independent sets
then proves that fractional equality $2^n$ occurs exactly for
disjoint unions of isolated vertices and edges.
The counting bound $W(G)\le2^n$ alone also follows from the
classical antipodal-set bound of Danzer and Gr\"unbaum~\cite{DG};
Remark~\ref{rem:graph-antipodal} gives this deduction explicitly.
It is distinct from the exact illumination identities.

For a nondecreasing submodular function $f$ with
$f(\varnothing)=0$ and $f(\{j\})>0$, let
\[
 K_f=\left\{z\in\C^n:\sum_{j\in A}|z_j|\le f(A)
                      \text{ for every }A\subseteq[n]\right\}.
\]
Theorem~\ref{thm:submodular} proves $\ill^*(K_f)\le2^n$.
Intersection of tight sets permits each zero coordinate of a boundary
point to be assigned to a nonzero coordinate present in the same
tight sets. Random orders and arguments, with suitably decreasing
magnitudes, then give a uniform illumination probability.

Proposition~\ref{prop:weighted-constraints} uses that assignment
condition for positive weighted inequalities. It proves the
fractional bound $2^n$, an explicit ordinary bound in every
dimension, and the asymptotic estimate
$\ill(K)\le(2+o(1))n\log n\,2^n$. Laminar families satisfy the
condition for arbitrary positive coefficients and right sides.
The proof includes the finite approximation and covering argument
needed for the ordinary bounds.

Section~\ref{sec:fractional-candidate} formulates the selected
higher-dimensional equality conjecture using products of discs
and two-dimensional constraint bodies. The exact classifications
proved for Hanner and graph bodies do not establish that conjecture
for arbitrary unconditional bodies.

\section{Notation and preliminary facts}\label{sec:preliminaries}

Write $[n]=\{1,\ldots,n\}$, $\mathbb D=\{z\in\C:|z|\le1\}$,
and $\R_+=[0,\infty)$. A convex body is a compact convex set with
nonempty interior in the underlying real space. It is complex
$1$-unconditional if it is invariant under independent rotations of
its coordinates. Its Minkowski norm is denoted by $\norm{\cdot}$.
For $z\in\C^n$, write $|z|=(|z_1|,\ldots,|z_n|)$ and
$\supp(z)=\{j\in[n]:z_j\ne0\}$. We also write
\[
 Z_x=\{j\in[n]:x_j=0\}.
\]

A nonzero vector $d$ illuminates $x\in\partial K$ if
$x+td\in\operatorname{int}K$ for some $t>0$. The least cardinality of
a family illuminating every boundary point is $\ill(K)$.
A finite nonnegative Borel measure $\mu$ on $\C^n\setminus\{0\}$
fractionally illuminates $K$ if
\[
 \mu\{d:d\text{ illuminates }x\}\ge1\qquad(x\in\partial K).
\]
The infimum of the total masses of such measures is $\ill^*(K)$.

We call $K$ normalized when $e_j\in\partial K$ for every $j\in[n]$.
Positive diagonal rescaling gives this normalization, and illumination
numbers are invariant under invertible linear maps. Coordinate
contractions preserve membership, as proved below; consequently a
normalized body satisfies $K\subseteq\mathbb D^n$ and contains each
unit coordinate disc.

\begin{lemma}\label{lem:section-contraction}
For a complex $1$-unconditional convex body $K$, the following statements hold.
\begin{enumerate}
\item If $|w_j|\le|z_j|$ for every $j$, then $\norm{w}\le\norm{z}$.
\item For every real linear subspace $E\subseteq\C^n$,
\[
 \operatorname{relint}(K\cap E)=E\cap\operatorname{int}K.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Invariance under all coordinate rotations implies central symmetry.
Because $K$ has nonempty interior, its center $0$ is interior: if
an open Euclidean ball of radius $r$ around $a$ lies in $K$, the same
is true around $-a$, and convexity puts the ball of radius $r$ around
$0$ in $K$. Its Minkowski functional is therefore a norm, with
$\operatorname{int}K=\{z:\norm{z}<1\}$.

Every number $\lambda\in\C$ with $|\lambda|\le1$ is a convex
combination of two unit complex numbers. Explicitly, if
$\lambda=se^{\ii\theta}$, $0\le s\le1$, then
\[
 \lambda=\frac{1+s}{2}e^{\ii\theta}
          +\frac{1-s}{2}(-e^{\ii\theta}).
\]
Thus contracting a single coordinate by $\lambda$ preserves membership
in $K$, by convexity and rotation invariance. Applying these contractions
one coordinate at a time proves coordinatewise monotonicity of membership.
Apply the same fact to every dilation of $K$ to obtain the norm inequality
in part~1. Coordinates with $z_j=0$ also have $w_j=0$, so cause no exception.

The inclusion from right to left in part~2 follows by intersecting an
ambient open ball with $E$. For the reverse inclusion, let
$y\in\operatorname{relint}(K\cap E)$. If $y=0$ there is nothing to prove.
Otherwise relative interior gives an $s>0$ with $(1+s)y\in K\cap E$.
Consequently $\norm{y}\le(1+s)^{-1}<1$, as required.

\end{proof}

The illumination relation is open: for each fixed positive $t$,
the condition $x+td\in\operatorname{int}K$ is open in $(x,d)$,
and illumination is the union of these conditions over $t>0$.
Its sections are therefore Borel measurable. Invertible linear
maps preserve ordinary illumination and push fractional illuminating
measures forward without changing their mass.

We use the exact ordinary polydisc value
$\ill(\mathbb D^k)=2^{k+1}-1$ from~\cite[Theorem~1.4]{RSS}.
Boltyanski and Martini had asserted this formula earlier~\cite{BM};
\cite[Remark~2.8]{RSS} identifies an error in that construction and
supplies a corrected proof. Our ordinary arguments use the latter.
The value $\ill^*(\mathbb D^k)=2^k$ is also known
\cite[Theorem~1.3]{RSS}; its direct proof is included in the
fractional arguments below. All numbered citations to~\cite{RSS}
refer to the published version.
The value seven for a product of two smooth planar bodies is also
recorded in~\cite[Theorem~2]{BB}, with attribution to~\cite{BM}.
The direct vector sums in these references are Cartesian products
on complementary subspaces; they are different from the
$\ell_1$ sums used below.

\section{Complex Hanner bodies}\label{sec:hanner}

The construction below replaces the intervals in the real Hanner
construction~\cite{Hanner} by complex discs. For the real recursive
description and its geometry, see also~\cite[Sections~1 and~3]{Kim}.
These references concern the underlying family. Complete proofs of the
complex illumination formulas and equality cases are given below.

A \emph{complex Hanner body} is obtained recursively from the unit
disc $\mathbb D\subset\C$ by taking Cartesian products and
$\ell_1$ sums on disjoint coordinate blocks. For bodies $A$ and $B$
with Minkowski norms $\|\cdot\|_A$ and $\|\cdot\|_B$, these operations
are
\begin{align*}
 A\times B&=\{(x,y):\max\{\|x\|_A,\|y\|_B\}\le1\},\\
 A\oplus_1B&=\{(x,y):\|x\|_A+\|y\|_B\le1\}.
\end{align*}
Every resulting body $H\subset\C^n$ is normalized and complex
$1$-unconditional. Write $\operatorname{ext}H$ for its extreme points
and define
\[
 \mathcal S(H)=\{\supp(x):x\in\operatorname{ext}H\},\qquad
 F_H(t)=\sum_{S\in\mathcal S(H)}t^{|S|}.
\]
These definitions depend on $H$, not on a choice of recursive
description. For a nonempty $S\subseteq[n]$, put
\begin{align*}
 E_S&=\{z\in\C^n:z_j=0\text{ for }j\notin S\},\\
 \mathbb D^S&=\{z\in E_S:|z_j|\le1\text{ for }j\in S\},
\end{align*}
and let
\[
 T_S=\{z\in E_S:|z_j|=1\text{ for }j\in S\}
\]
be its coordinate torus.

\begin{theorem}\label{thm:hanner-formulas}
For every complex Hanner body $H$,
\begin{equation}\label{eq:hanner-formulas}
 \ill(H)=2F_H(2)-F_H(1),\qquad \ill^*(H)=F_H(2).
\end{equation}
The polynomial is computed recursively by
\begin{equation}\label{eq:hanner-recursion}
 F_{\mathbb D}(t)=t,\qquad
 F_{A\times B}(t)=F_A(t)F_B(t),\qquad
 F_{A\oplus_1B}(t)=F_A(t)+F_B(t).
\end{equation}
\end{theorem}

We first describe the extreme points and explain why directions
illuminating different tori must be counted separately.

\begin{lemma}\label{lem:hanner-extreme}
For a complex Hanner body $H$,
\[
 \operatorname{ext}H=\bigsqcup_{S\in\mathcal S(H)}T_S,
 \qquad H=\operatorname{conv}(\operatorname{ext}H).
\]
Every point of $H$ is a finite convex combination of these extreme
points. Moreover, $H\cap E_S=\mathbb D^S$ for every
$S\in\mathcal S(H)$, and \eqref{eq:hanner-recursion} holds.
\end{lemma}
\begin{proof}
The extreme points of a disc are its unit circle, and each point
of the disc is a convex combination of two circle points. We prove
the remaining assertions inductively, using
\begin{align}
 \operatorname{ext}(A\times B)
   &=\operatorname{ext}A\times\operatorname{ext}B,
       \label{eq:hanner-product-extreme}\\
 \operatorname{ext}(A\oplus_1B)
   &=(\operatorname{ext}A\times\{0\})
        \cup(\{0\}\times\operatorname{ext}B).
       \label{eq:hanner-sum-extreme}
\end{align}
For \eqref{eq:hanner-product-extreme}, if one coordinate block is
not extreme, a nontrivial convex decomposition in that block gives
one in the product. Conversely, a convex decomposition of a point
whose two blocks are extreme must be constant in each block.

For \eqref{eq:hanner-sum-extreme}, an extreme point lies on the
boundary, where $\|x\|_A+\|y\|_B=1$. If both blocks are nonzero,
the identity
\[
 (x,y)=\|x\|_A\left(\frac{x}{\|x\|_A},0\right)
       +\|y\|_B\left(0,\frac{y}{\|y\|_B}\right)
\]
is a nontrivial convex decomposition. Thus an extreme point has
one block zero, and its other block must be extreme in the
corresponding factor. Conversely, suppose $x\in\operatorname{ext}A$
and $(x,0)$ is a convex combination, with both weights positive,
of $(x^1,y^1),(x^2,y^2)\in A\oplus_1B$. Since $x^1,x^2\in A$,
extremality gives $x^1=x^2=x$. Now $\|x\|_A=1$, so the sum
constraint forces $y^1=y^2=0$. This proves extremality of $(x,0)$;
the other branch is identical.

Finite convex representations also persist under both operations.
For a product, multiply the coefficients in finite convex
representations of its two blocks. For a sum, use
\[
 A\oplus_1B=\operatorname{conv}\bigl((A\times\{0\})
                                \cup(\{0\}\times B)\bigr)
\]
and then the representations in the factors. The displayed
identity follows directly from the norm inequality: for a point
with $\alpha=\|x\|_A$, $\beta=\|y\|_B$ and $\alpha+\beta\le1$,
use weights $\alpha,\beta,1-\alpha-\beta$ on the two normalized
blocks and zero, omitting zero weights. The reverse inclusion is
convexity. The induction therefore proves the finite convex-hull
assertion as well as the extreme-point identities.

At a product, the supports are precisely $S\cup R$ with
$S\in\mathcal S(A)$ and $R\in\mathcal S(B)$; their intersections
with the two coordinate blocks recover $S$ and $R$ uniquely.
At a sum, the support families are united without repetitions,
since their nonempty sets lie in disjoint blocks. The two identities
above now give the asserted disjoint union of tori and the
polynomial recursion. The supports themselves may intersect;
the tori for distinct supports are disjoint.

Finally, $T_S\subset H$ implies
$\mathbb D^S=\operatorname{conv}T_S\subset H\cap E_S$.
The convex-hull identity follows by taking products of finite
circle representations in the coordinates of $S$. The reverse
inclusion follows from $H\subseteq\mathbb D^n$.
\end{proof}

\begin{lemma}\label{lem:hanner-distinct-tori}
If $S,R\in\mathcal S(H)$ are distinct, no direction illuminates
both a point of $T_S$ and a point of $T_R$.
\end{lemma}
\begin{proof}
We induct on the recursive construction. The assertion is vacuous
for a disc. For $H=A\times B$, a direction illuminating $(x,y)$
has projections illuminating $x$ in $A$ and $y$ in $B$, since
interior membership in the product requires interior membership
in both factors. Distinct supports differ in at least one factor,
where the induction hypothesis rules out a common direction.

For $H=A\oplus_1B$, a direction $d=(v,w)$ illuminating $(x,0)$,
with $\|x\|_A=1$, satisfies for some $s>0$
\[
 1>\|x+sv\|_A+s\|w\|_B
   \ge1-s\|v\|_A+s\|w\|_B.
\]
Thus $\|v\|_A>\|w\|_B$. Illuminating a point $(0,y)$ in the
other branch requires $\|w\|_B>\|v\|_A$, which is impossible
for the same direction. If both tori lie in the same branch,
projection of an illuminating direction illuminates the
corresponding points of that factor. The induction hypothesis
again applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hanner-formulas}]
The recursion follows from Lemma~\ref{lem:hanner-extreme}. We
first justify the reduction to extreme points for both illumination
numbers. The ordinary reduction is the argument of
\cite[Lemma~2.1]{RSS}; we give it explicitly, including the
inclusion of direction sets needed for measures. For $x\in\partial H$, let
\[
 \mathcal I_H(x)=\{d\in\C^n\setminus\{0\}:
                         d\text{ illuminates }x\}.
\]
By Lemma~\ref{lem:hanner-extreme}, write
$x=\sum_{k\in[M]}\lambda_k y^k$, where
$y^k\in\operatorname{ext}H$, $\lambda_k>0$ and $\sum_k\lambda_k=1$.
Fix one index $k$ before choosing a direction. If
$y^k+sd\in\operatorname{int}H$, then
\[
 x+\lambda_k sd
   =\lambda_k(y^k+sd)+\sum_{h\ne k}\lambda_hy^h
       \in\operatorname{int}H.
\]
Indeed, its $H$-norm is at most
$\lambda_k\|y^k+sd\|_H+1-\lambda_k<1$. Consequently
\begin{equation}\label{eq:hanner-extreme-transfer}
 \mathcal I_H(y^k)\subseteq\mathcal I_H(x).
\end{equation}
A set illuminating every extreme point therefore illuminates
the boundary. Likewise, a measure assigning mass at least one
to $\mathcal I_H(y)$ for each extreme point $y$ assigns mass
at least one to $\mathcal I_H(x)$ for every boundary point $x$.
No choice of the extreme point depending on the direction is needed.

For the ordinary lower bound, take any finite illuminating set
$D$ and, for each $S\in\mathcal S(H)$, let $D_S$ consist of its
directions illuminating at least one point of $T_S$. These groups
are pairwise disjoint by Lemma~\ref{lem:hanner-distinct-tori}.
If $d$ illuminates $x\in T_S$, then $H\subseteq\mathbb D^n$
implies $|x_j+sd_j|<1$ for $j\in S$ at some positive step.
Expanding the square gives
\begin{equation}\label{eq:hanner-inward}
 \operatorname{Re}(\overline{x_j}d_j)<0\qquad(j\in S).
\end{equation}
Thus the projections of $D_S$ illuminate every point of $T_S$
in the polydisc $\mathbb D^S$. They also illuminate its entire
boundary by the finite convex-combination argument above, applied
to that polydisc. Every such projection is nonzero; even if some
projections coincide, their number is at most $|D_S|$. The exact
polydisc theorem~\cite[Theorem~1.4]{RSS} therefore gives
\[
 |D|\ge\sum_{S\in\mathcal S(H)}|D_S|
       \ge\sum_{S\in\mathcal S(H)}(2^{|S|+1}-1).
\]

For the matching upper bound, embed an optimal illuminating set
of $\mathbb D^S$ in $E_S$ for each $S\in\mathcal S(H)$, with
zero coordinates outside $S$. It has $2^{|S|+1}-1$ directions.
Lemma~\ref{lem:hanner-extreme} gives $H\cap E_S=\mathbb D^S$,
and Lemma~\ref{lem:section-contraction}(2) identifies the relative
interior of this section with $E_S\cap\operatorname{int}H$.
The embedded directions therefore illuminate $T_S$ in $H$.
Their union illuminates all extreme points, and hence all of
$\partial H$ by \eqref{eq:hanner-extreme-transfer}. This proves
\[
 \ill(H)=\sum_{S\in\mathcal S(H)}(2^{|S|+1}-1)
        =2F_H(2)-F_H(1).
\]

For the fractional lower bound, define the direction sets
\[
 R_S=\bigcup_{x\in T_S}\mathcal I_H(x)
       \qquad(S\in\mathcal S(H)).
\]
They are open and pairwise disjoint. Openness follows because,
for each fixed positive step, the condition
$x+sd\in\operatorname{int}H$ is open jointly in $(x,d)$;
taking the union over steps gives an open illumination relation.
Its sections $\mathcal I_H(x)$ and their unions $R_S$ are open.
Disjointness is Lemma~\ref{lem:hanner-distinct-tori}.

Let $\sigma_S$ be Haar probability measure on $T_S$, that is,
the product of the uniform probability measures on its coordinate
circles. For any fixed direction $d$, the necessary conditions
\eqref{eq:hanner-inward} hold on a set of $\sigma_S$-measure
$2^{-|S|}$ if all $d_j$, $j\in S$, are nonzero, and on an empty
set otherwise. Each nonzero coordinate imposes one open
semicircle, of measure $1/2$. It follows that
\[
 \sigma_S\{x\in T_S:d\in\mathcal I_H(x)\}
       \le2^{-|S|}\mathbf1_{R_S}(d).
\]
Here $\mathbf1_{R_S}$ is the indicator function of $R_S$.
For a fractional illuminating measure $\mu$, the open relation
is Borel measurable, so Tonelli's theorem yields
\begin{align*}
 1
 &\le\int_{T_S}\mu(\mathcal I_H(x))\,d\sigma_S(x)\\
 &=\int_{\C^n\setminus\{0\}}
       \sigma_S\{x\in T_S:d\in\mathcal I_H(x)\}\,d\mu(d)\\
 &\le2^{-|S|}\mu(R_S).
\end{align*}
Summing over the disjoint $R_S$ gives
$\mu(\C^n\setminus\{0\})\ge\sum_S2^{|S|}=F_H(2)$.

For the upper bound, view each $\sigma_S$ instead as a probability
measure on directions in $E_S$, still with unit moduli on $S$
and zeros outside $S$, and put
\[
 \mu=\sum_{S\in\mathcal S(H)}2^{|S|}\sigma_S.
\]
All these directions are nonzero. At any $x\in T_S$, independent
uniform coordinates satisfy \eqref{eq:hanner-inward} with
probability exactly $2^{-|S|}$. For directions supported on $S$,
these inequalities are sufficient: a sufficiently small positive
step enters the relative interior of $\mathbb D^S$, hence the
interior of $H$. Therefore
$2^{|S|}\sigma_S(\mathcal I_H(x))=1$. The measure $\mu$
illuminates every extreme point and, by
\eqref{eq:hanner-extreme-transfer}, every boundary point.
Its total mass is $F_H(2)$, proving the fractional formula.
\end{proof}

\begin{corollary}\label{cor:hanner-equality}
Let $H\subset\C^n$ be a complex Hanner body, and put
\[
 B=\mathbb D\oplus_1\mathbb D
   =\{(z,w)\in\C^2:|z|+|w|\le1\}.
\]
Then $\ill^*(H)\le2^n$, with equality precisely when, after a
coordinate permutation,
\[
 H=\mathbb D^p\times B^r,\qquad
 p,r\in\mathbb Z_{\ge0},\quad p+2r=n.
\]
Factors with exponent zero are omitted. For these bodies,
\begin{equation}\label{eq:hanner-equality-family}
 F_H(t)=2^rt^{p+r},\qquad \ill(H)=2^{n+1}-2^r.
\end{equation}
Moreover, $\ill(H)\le2^{n+1}-1$, with equality precisely for
$H=\mathbb D^n$. For $n\ge2$ and $H\ne\mathbb D^n$,
\[
 \ill(H)\le2^{n+1}-2,
\]
with equality precisely for coordinate permutations of
$\mathbb D^{n-2}\times B$.
\end{corollary}
\begin{proof}
We prove $F_H(2)\le2^n$ by induction, retaining the equality
conditions. It holds for a disc. A product of factors $A_1,A_2$
of dimensions $a,b\ge1$ satisfies
$F_{A_1\times A_2}(2)=F_{A_1}(2)F_{A_2}(2)\le2^{a+b}$, with equality if
and only if both factors attain equality. At a sum,
\[
 F_{A_1\oplus_1A_2}(2)=F_{A_1}(2)+F_{A_2}(2)
        \le2^a+2^b\le2^{a+b}.
\]
The last inequality is equivalent to $2^{-a}+2^{-b}\le1$.
Both terms are at most $1/2$, so equality occurs exactly when
$a=b=1$. In that case the factors are discs and their sum is $B$.
Inductively, equality is possible exactly for products of discs
and copies of $B$, up to coordinate permutation. Conversely,
every such product attains equality. The recursion gives
$F_B(t)=2t$ and then \eqref{eq:hanner-equality-family}.

Let $c_H=F_H(1)=|\mathcal S(H)|$. Its recursion multiplies at a
product and adds at a sum, starting from one for a disc. Thus
$c_H=1$ if and only if $H=\mathbb D^n$: a sum has at least two
supports, while a product has one only when both factors do.
The exact formula therefore gives
\[
 \ill(H)=2F_H(2)-c_H\le2^{n+1}-c_H.
\]
This proves the ordinary bound and its polydisc equality case.
If $H\ne\mathbb D^n$, then $c_H\ge2$, proving the stricter bound.
Equality in that bound implies
\[
 2\bigl(2^n-F_H(2)\bigr)+c_H=2.
\]
The first term is nonnegative and $c_H\ge2$, so
$F_H(2)=2^n$ and $c_H=2$. The classification already proved
gives $H=\mathbb D^p\times B^r$, after a coordinate permutation,
with $c_H=2^r$. Consequently $r=1$ and $p=n-2$.
Conversely, this body attains the stated value by
\eqref{eq:hanner-equality-family}.
\end{proof}

All numerical conclusions are preserved by invertible complex
linear maps: directions are mapped bijectively and illuminating
measures are pushed forward with unchanged total mass. The
coordinate descriptions in Corollary~\ref{cor:hanner-equality}
refer to the recursively defined class above; for its linear
images they become statements of complex linear equivalence.

\begin{remark}\label{rem:published-fractional-conjecture}
The equality clause of \cite[Conjecture~1.2]{RSS} proposes that
only linear images of the polydisc have fractional illumination
number $2^n$. Corollary~\ref{cor:hanner-equality} gives
$\ill^*(B)=4$ in complex dimension two, although $B$ is not a
linear image of $\mathbb D^2$. Indeed,
Lemma~\ref{lem:hanner-extreme} gives
\[
 \operatorname{ext}B=(\partial\mathbb D\times\{0\})
       \cup(\{0\}\times\partial\mathbb D),\qquad
 \operatorname{ext}(\mathbb D^2)=
       \partial\mathbb D\times\partial\mathbb D.
\]
The first set has two connected components, whereas the second is
connected. An invertible real-linear map preserves extreme points
and connectedness, so even real-linear equivalence is impossible.
Thus the published equality clause fails; its proposed upper bound
is unaffected. Section~\ref{sec:fractional-candidate} states a
replacement equality conjecture for the unconditional class.
\end{remark}

\section{Bodies defined by graphs}\label{sec:graph-bodies}

Let $G$ be a finite simple graph on $[n]$, where $n\ge1$, and let
$\mathcal M(G)$ be the family of its inclusion-maximal independent
vertex sets. Using the coordinate polydiscs and tori defined in
Section~\ref{sec:hanner}, put
\[
 K_G=\operatorname{conv}\bigcup_{S\in\mathcal M(G)}\mathbb D^S,
 \qquad W(G)=\sum_{S\in\mathcal M(G)}2^{|S|}.
\]
Every singleton extends to a maximal independent set, so $K_G$
contains every unit coordinate disc. It is a normalized complex
$1$-unconditional convex body and is contained in $\mathbb D^n$.
Moreover,
\[
 K_G=\operatorname{conv}\bigcup_{S\in\mathcal M(G)}T_S,
 \qquad K_G\cap E_S=\mathbb D^S\quad(S\in\mathcal M(G)).
\]
The first identity follows from $\mathbb D^S=\operatorname{conv}T_S$;
the second follows from the defining containment and
$K_G\subseteq\mathbb D^n$. Every point of $K_G$ is a finite convex
combination of points from the indicated tori.

The positive real section is the stable-set polytope of $G$, a
classical graph polytope studied, for example, by Chv\'atal~\cite{Chvatal}:
\[
 K_G\cap\R_+^n
 =\operatorname{conv}\{\mathbf1_I:I\subseteq[n]
                                  \text{ is independent in }G\}.
\]
Here $\mathbf1_I$ has coordinate one on $I$ and zero elsewhere.
To check the identity, put $Q_S=\mathbb D^S\cap\R_+^n$ and
$P=\operatorname{conv}\bigcup_{S\in\mathcal M(G)}Q_S$.
The vertices of $Q_S$ are the vectors $\mathbf1_I$ with $I\subseteq S$,
and every independent set extends to a maximal one. Also, $P$ is
closed under decreasing coordinates. Indeed, if
$q=\sum_k\lambda_k q^k\in P$, where $q^k\in Q_{S_k}$, and
$0\le u\le q$, put
\[
 w^k_j=\begin{cases}(u_j/q_j)q^k_j,&q_j>0,\\0,&q_j=0.\end{cases}
\]
Then $w^k\in Q_{S_k}$ and $u=\sum_k\lambda_k w^k\in P$.
For a convex combination $z=\sum_k\lambda_k z^k$ of points in
the complex polydiscs, the triangle inequality gives
$|z|\le\sum_k\lambda_k|z^k|\in P$. Hence $K_G\cap\R_+^n\subseteq P$;
the reverse inclusion follows from $Q_S\subseteq K_G$.
The full real section $K_G\cap\R^n$ is the unconditional extension
of this stable-set polytope, as studied in~\cite[Sections~3--4]{KOS}.
Graph descriptions of real spaces with unconditional bases were
studied by Reisner~\cite{Reisner}. In the real Hanner case, supports
of vertices are maximal independent sets of the associated graph;
see~\cite[Section~6]{Kim}. The illumination formulas below are
proved directly for every finite simple graph.

\begin{remark}\label{rem:hanner-graph-relation}
The graph class contains the complex Hanner class. To see this,
let $G_1,G_2$ have disjoint nonempty vertex sets. Write
$G_1\sqcup G_2$ for their disjoint union and $G_1\vee G_2$ for
their join, obtained by adding every edge between the two sets.
Then
\[
 K_{G_1\sqcup G_2}=K_{G_1}\times K_{G_2},\qquad
 K_{G_1\vee G_2}=K_{G_1}\oplus_1K_{G_2}.
\]
Indeed, a maximal independent set in the disjoint union is exactly
$S_1\cup S_2$ with $S_i\in\mathcal M(G_i)$: independence and
maximality can be tested separately in each component. Its
coordinate polydisc is $\mathbb D^{S_1}\times\mathbb D^{S_2}$.
Taking convex hulls gives the product identity, since multiplying
the coefficients in two finite convex representations represents
each point of the product. In the join, an independent set lies
entirely in one vertex set, and it is maximal precisely when it is
maximal there. Taking convex hulls therefore gives
$\operatorname{conv}((K_{G_1}\times\{0\})\cup
(\{0\}\times K_{G_2}))=K_{G_1}\oplus_1K_{G_2}$.
A single vertex gives $\mathbb D$. Recursion now identifies bodies
of graphs built from single vertices by these two operations
(the cographs) with complex Hanner bodies. The support families
agree by Lemma~\ref{lem:hanner-extreme}, so the graph formula
specializes to \eqref{eq:hanner-formulas}. The corresponding real
product and sum identities are recorded in~\cite[Section~4]{KOS}.
\end{remark}

\begin{theorem}\label{thm:graph-formulas}
For every finite simple graph $G$ on $[n]$,
\begin{equation}\label{eq:graph-formulas}
 \ill(K_G)=\sum_{S\in\mathcal M(G)}(2^{|S|+1}-1),
 \qquad
 \ill^*(K_G)=\sum_{S\in\mathcal M(G)}2^{|S|}.
\end{equation}
\end{theorem}
\begin{proof}
First we show that no direction illuminates points from two distinct
tori $T_S,T_R$, with $S,R\in\mathcal M(G)$. Distinct maximal
independent sets are incomparable, so choose $r\in R\setminus S$.
Maximality of $S$ supplies a neighbor $s\in S$ of $r$.
Since $R$ is independent, $s\notin R$. Every independent set
contains at most one of $s,r$. Thus
\begin{equation}\label{eq:graph-edge-inequality}
 |z_s|+|z_r|\le1\qquad(z\in K_G).
\end{equation}
If $d$ illuminates $x\in T_S$, then for some $t>0$,
\[
 |x_s+td_s|+t|d_r|<1.
\]
The inequality is strict at an interior point of $K_G$.
The reverse triangle inequality and $|x_s|=1$ give
$|d_s|>|d_r|$. Illuminating any point of $T_R$ instead forces
$|d_r|>|d_s|$. This proves the claimed separation.

Write $\mathcal I_{K_G}(x)$ for the nonzero directions illuminating
$x$, and define the open direction sets
\[
 R_S=\bigcup_{x\in T_S}\mathcal I_{K_G}(x)
 \qquad(S\in\mathcal M(G)).
\]
They are pairwise disjoint by the preceding argument. They are open
because the illumination relation is open, as in the proof of
Theorem~\ref{thm:hanner-formulas}. If $d$ illuminates $x\in T_S$,
the containment $K_G\subseteq\mathbb D^n$ implies
\begin{equation}\label{eq:graph-inward}
 \operatorname{Re}(\overline{x_j}d_j)<0\qquad(j\in S).
\end{equation}
Indeed, at an interior step $|x_j+td_j|^2<1$, and expanding the
square with $|x_j|=1$ gives this strict inequality.

Let $D$ be a finite illuminating family and put $D_S=D\cap R_S$.
Projection of $D_S$ onto $E_S$ illuminates the torus of
$\mathbb D^S$ by \eqref{eq:graph-inward}, hence its entire boundary
by the convex-combination argument in
\eqref{eq:hanner-extreme-transfer}. The projected directions are
nonzero and their number is at most $|D_S|$. The exact polydisc
theorem~\cite[Theorem~1.4]{RSS} gives
\[
 |D|\ge\sum_{S\in\mathcal M(G)}|D_S|
 \ge\sum_{S\in\mathcal M(G)}(2^{|S|+1}-1).
\]
For the reverse inequality, embed an optimal illuminating family
for each $\mathbb D^S$ in $E_S$, setting coordinates outside $S$
to zero. A direction in this family illuminates the corresponding
torus point in $K_G$, since an interior step in the coordinate
polydisc belongs to $\operatorname{int}K_G$ by
Lemma~\ref{lem:section-contraction}(2). Their union illuminates
all the tori. For any $x\in\partial K_G$, choose a finite
representation $x=\sum_k\lambda_k y^k$ with $\lambda_k>0$,
$\sum_k\lambda_k=1$, and $y^k$ on these tori. Fix one $k$.
If $y^k+td\in\operatorname{int}K_G$, then
\[
 x+\lambda_k td
 =\lambda_k(y^k+td)+\sum_{h\ne k}\lambda_h y^h
 \in\operatorname{int}K_G.
\]
Thus the union illuminates the entire boundary, proving the ordinary
formula. This same argument transfers fractional illumination from
the tori to the boundary, with $k$ fixed before choosing $d$.

For each $S$, let $\sigma_S$ be product uniform probability measure
on $T_S$. A fixed direction satisfies \eqref{eq:graph-inward} on
$\sigma_S$-mass $2^{-|S|}$ if all its coordinates in $S$ are
nonzero, and on zero mass otherwise. Hence
\[
 \sigma_S\{x:d\in\mathcal I_{K_G}(x)\}
 \le2^{-|S|}\mathbf1_{R_S}(d).
\]
For every fractional illuminating measure $\mu$, Tonelli's theorem
for the open illumination relation yields
\[
 1\le\int_{T_S}\mu(\mathcal I_{K_G}(x))\,d\sigma_S(x)
 \le2^{-|S|}\mu(R_S).
\]
Summing over the disjoint $R_S$ gives $\mu(\C^n\setminus\{0\})
\ge W(G)$. Conversely, regard $\sigma_S$ as a measure on directions
supported on $S$. At $x\in T_S$, its directions satisfy
\eqref{eq:graph-inward} with probability $2^{-|S|}$. Such a
direction enters the relative interior of $\mathbb D^S$ and hence
the interior of $K_G$. Consequently
\[
 \mu=\sum_{S\in\mathcal M(G)}2^{|S|}\sigma_S
\]
fractionally illuminates every torus and then the whole boundary.
Its mass is $W(G)$, proving the fractional formula.
\end{proof}

\begin{corollary}\label{cor:graph-equality}
For every graph $G$ on $[n]$, $\ill^*(K_G)\le2^n$. Equality holds
if and only if $G$ is a disjoint union of isolated vertices and edges.
If $G$ has a vertex of degree at least two, then
\begin{equation}\label{eq:graph-fractional-gap}
 \ill^*(K_G)\le3\cdot2^{n-2}.
\end{equation}
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:graph-formulas}, it suffices to estimate $W(G)$.
For the graph with no vertices, set
$\mathcal M(G)=\{\varnothing\}$ and $W(G)=1$. We induct on the
number of vertices. For a vertex $v$, let $N[v]$ be its closed
neighborhood, and let $G-A$ denote the induced graph after deleting
a vertex set $A$. The maximal independent sets containing $v$ are
exactly
\[
 \{v\}\cup R,\qquad R\in\mathcal M(G-N[v]).
\]
To check this, vertices adjacent to $v$ are excluded, and maximality
on the remaining vertices is exactly maximality in $G-N[v]$.
Every maximal independent set omitting $v$ is still maximal in
$G-\{v\}$: a vertex that could be added there could also be added
in $G$. Therefore
\[
 W(G)\le W(G-\{v\})+2W(G-N[v]).
\]
If $v$ has degree $d\ge1$, induction gives
\[
 W(G)\le2^{n-1}+2^{n-d}\le2^n.
\]
For $d\ge2$ the right side is at most $3\cdot2^{n-2}$.
If $v$ is isolated, every maximal independent set contains it and
$W(G)=2W(G-\{v\})\le2^n$. This proves the bound for all graphs.

If every degree is at most one, write $p$ for the number of isolated
vertices and $r$ for the number of edges, so $p+2r=n$. A maximal
independent set contains every isolated vertex and exactly one endpoint
of each edge. There are $2^r$ such sets, each of size $p+r$, and hence
\[
 W(G)=2^r2^{p+r}=2^n.
\]
After arranging the connected components on disjoint coordinate
blocks, these graphs also satisfy $K_G=\mathbb D^p\times B^r$.
Indeed, an isolated vertex contributes a disc, an edge contributes
$\operatorname{conv}((\mathbb D\times\{0\})\cup
(\{0\}\times\mathbb D))=B$, and convex hull commutes with finite
Cartesian products by multiplying the coefficients of convex
combinations in the factors.
If any degree is at least two, \eqref{eq:graph-fractional-gap} is
strictly smaller than $2^n$. These cases prove the classification.
\end{proof}

\begin{remark}\label{rem:graph-antipodal}
The estimate $W(G)\le2^n$ is also a consequence of the classical
bound for antipodal sets~\cite{DG}. Here is a direct verification
of this application. Put
\[
 V_G=\{v\in\{-1,0,1\}^n:\supp(v)\in\mathcal M(G)\},
 \qquad P=\operatorname{conv}V_G.
\]
Then $|V_G|=W(G)$ and $P$ has nonempty interior: for each $j$,
choose a maximal independent set containing $j$ and average the
signs on its other coordinates to obtain $\pm e_j\in P$.
For distinct $u,v\in V_G$, we exhibit a linear functional $f$
with $f(u)=1$, $f(v)=-1$, and $|f|\le1$ on $P$.
If the supports agree, some coordinate has opposite signs;
take $f(x)=u_jx_j$ there. If the supports are $S\ne R$, choose
$r\in R\setminus S$ and a neighbor $s\in S\setminus R$ as in
the graph-formula proof. Then
\[
 f(x)=u_sx_s-v_rx_r
\]
has the required values. Its bound follows from
$|x_s|+|x_r|\le1$ on $P$, since every independent set contains
at most one endpoint of an edge. Thus $V_G$ is antipodal.
For completeness, the sets $(u+P)/2$, $u\in V_G$, lie in $P$
and have pairwise disjoint interiors. Otherwise
$u+a=v+b$ for $a,b\in\operatorname{int}P$; the functional just
constructed would give $2=f(b)-f(a)<2$. Taking volumes yields
\[
 |V_G|\,2^{-n}\vol(P)\le\vol(P),
\]
and hence $W(G)\le2^n$. This argument alone supplies neither the
complex illumination identities nor the graph-specific strict bound;
those are established in the preceding proofs.
\end{remark}

\section{Bodies defined by submodular constraints}\label{sec:submodular}

Let $f:2^{[n]}\to[0,\infty)$ satisfy $f(\varnothing)=0$,
$f(\{j\})>0$ for every $j\in[n]$, and
\[
 f(A)\le f(B)\quad(A\subseteq B),\qquad
 f(A)+f(B)\ge f(A\cup B)+f(A\cap B)
 \quad(A,B\subseteq[n]).
\]
Thus $f$ is nondecreasing and submodular. Define
\begin{equation}\label{eq:submodular-body}
 K_f=\left\{z\in\C^n:\sum_{j\in A}|z_j|\le f(A)
                   \text{ for every }A\subseteq[n]\right\}.
\end{equation}
The positive real section is the independence polytope of a polymatroid,
in the sense of Edmonds~\cite{Edmonds}. Thus the defining polyhedral
construction is classical; the conclusion below concerns its complex
illumination number.
The singleton inequalities make $K_f$ bounded, and positivity of $f$ on
nonempty sets gives a neighborhood of zero in $K_f$. In particular,
$K_f$ is a complex $1$-unconditional convex body. This class includes
the bodies associated with loopless matroid independence polytopes and does not require permutation symmetry.

\begin{theorem}\label{thm:submodular}
For every function $f$ as above,
\begin{equation}\label{eq:submodular-fractional}
 \ill^*(K_f)\le2^n.
\end{equation}
\end{theorem}

\begin{proof}
Fix $x\in\partial K_f$, put $r_j=|x_j|$, and write
$S=\supp(x)$ and $Z_x=[n]\setminus S$. The set $S$ is nonempty.
Call $A\subseteq[n]$ tight when $r(A)=f(A)$, where
$r(A)=\sum_{j\in A}r_j$. Tight sets are closed under intersection
and union. We include the elementary submodular argument. For tight $A,B$,
\[
 f(A)+f(B)=r(A)+r(B)=r(A\cup B)+r(A\cap B)
 \le f(A\cup B)+f(A\cap B)\le f(A)+f(B),
\]
so equality holds throughout.

For each $j\in Z_x$ which belongs to a nonempty tight set, let $T_j$
be the intersection of all tight sets containing $j$. It is tight,
and
\[
 r(T_j)=f(T_j)\ge f(\{j\})>0.
\]
Choose $i(j)\in S\cap T_j$. For any remaining $j\in Z_x$, choose
$i(j)$ arbitrarily in $S$. These choices are made from $x$ before
choosing a random direction. They have the property
\begin{equation}\label{eq:submodular-parent}
 j\in A\cap Z_x,\quad A\text{ tight}
 \quad\Longrightarrow\quad i(j)\in A\cap S.
\end{equation}

Let $\pi:[n]\to[n]$ be a uniformly random bijection, interpreted as
the ranks of the coordinates. Independently choose uniform angles
$\theta_1,\ldots,\theta_n\in[0,2\pi)$, and set
\begin{equation}\label{eq:submodular-directions}
 d_j=\varepsilon^{\pi(j)-1}e^{\ii\theta_j},\qquad j\in[n],
 \qquad 0<\varepsilon<1.
\end{equation}
Consider the event
\[
 \pi(i(j))<\pi(j)\quad(j\in Z_x).
\]
For $i\in S$ let $d_i'$ be the number of $j\in Z_x$ assigned to $i$.
The sets consisting of a parent and its assigned coordinates are disjoint.
Their relative orders in a uniform permutation are independent, as is
seen by assigning independent uniform real numbers to all coordinates
and ranking them. Therefore the displayed event has probability
\begin{equation}\label{eq:submodular-order-probability}
 \prod_{i\in S}\frac1{d_i'+1}\ge
 \prod_{i\in S}2^{-d_i'}=2^{-|Z_x|}.
\end{equation}
Here $d+1\le2^d$ for every nonnegative integer $d$.

Fix $s\in(0,1)$ and require in addition
\begin{equation}\label{eq:submodular-angle-event}
 \cos(\theta_j-\arg x_j)\le-s\quad(j\in S).
\end{equation}
Its probability is $(\arccos(s)/\pi)^{|S|}$, independently of
the order event. We show that the two events imply illumination whenever
$\varepsilon/(1-\varepsilon)<s$.

For a nonempty tight set $A$, its first coordinate $j_0$ in the order
$\pi$ belongs to $S$: otherwise \eqref{eq:submodular-parent} would
give an earlier coordinate of $A$. The right derivative at $t=0$ of
$\sum_{j\in A}|x_j+td_j|$ equals
\[
 \sum_{j\in A\cap S}\varepsilon^{\pi(j)-1}
              \cos(\theta_j-\arg x_j)
 +\sum_{j\in A\cap Z_x}\varepsilon^{\pi(j)-1}.
\]
By \eqref{eq:submodular-angle-event}, it is at most
\begin{equation}\label{eq:submodular-derivative}
 \varepsilon^{\pi(j_0)-1}
       \left(-s+\frac{\varepsilon}{1-\varepsilon}\right)<0.
\end{equation}
The geometric series bounds all subsequent coordinates, irrespective
of which belong to $A$. All tight inequalities therefore become strict
for sufficiently small positive $t$. The remaining nonempty inequalities
are already strict and remain so by continuity. There are finitely many
inequalities, so one positive $t$ makes all of them strict. Their strict
intersection is open, and hence $x+td\in\operatorname{int}K_f$.
This argument includes zero coordinates and nonsmooth boundary points.

The distribution of $d$ in \eqref{eq:submodular-directions} depends on
$n,\varepsilon$ only. With $\varepsilon=s/(2+s)$, the illumination
probability at every boundary point is at least
\[
 2^{-|Z_x|}\left(\frac{\arccos s}{\pi}\right)^{|S|}
 \ge 2^{-n}\left(\frac{2\arccos s}{\pi}\right)^n.
\]
Scale this probability measure by the reciprocal of the last expression.
It fractionally illuminates every $K_f$, and all its directions are
nonzero. Taking the infimum as $s\downarrow0$ proves
\eqref{eq:submodular-fractional}; no limit measure is asserted to illuminate.

\end{proof}

\section{Positive weighted inequalities}\label{sec:weighted-constraints}

The assignment property \eqref{eq:submodular-parent} also applies to
certain weighted systems without submodularity. The coefficients now
affect the magnitudes of the chosen directions, while the number of
directions in the bounds below depends only on dimension.
The finite covering argument is related to the classical passage
from fractional to integral covers~\cite{Lovasz}. We give the
sampling and union-bound proof, with all constants, directly.

\begin{proposition}\label{prop:weighted-constraints}
Let $\mathcal F$ be a finite family of nonempty subsets of $[n]$,
let $c_{j,A}>0$ for $A\in\mathcal F$ and $j\in A$, and let $b_A>0$.
Suppose that
\[
 K=\left\{z\in\C^n:\sum_{j\in A}c_{j,A}|z_j|\le b_A
                       \quad(A\in\mathcal F)\right\}
\]
is bounded. At $x\in\partial K$, write $S=\supp(x)$ and call
$A\in\mathcal F$ tight when its inequality is an equality at $x$.
Assume that for every such $x$ and every $j\notin S$ belonging to a
tight set, there exists $i(j)\in S$ such that
\begin{equation}\label{eq:weighted-parent}
 j\in A,\quad A\text{ tight}\quad\Longrightarrow\quad i(j)\in A.
\end{equation}
Then $\ill^*(K)\le2^n$, and, writing $m_n=\lceil16\pi n\rceil$,
\begin{equation}\label{eq:weighted-ordinary}
 \ill(K)\le
 \left\lceil\frac43\,2^n
       \left[n\log\bigl((n+1)m_n\bigr)+1\right]\right\rceil.
\end{equation}
The ordinary estimate can be sharpened asymptotically to
\[
 \ill(K)\le(2+o(1))n\log n\,2^n.
\]
In particular, these conclusions hold for arbitrary positive
coefficients and right sides when $\mathcal F$ is laminar: any two
members are disjoint or one contains the other.
\end{proposition}
\begin{proof}
The finitely many positive right sides give a neighborhood of zero
inside $K$. Together with boundedness this makes $K$ a complex
$1$-unconditional convex body. Put
\[
 c_- =\min_{A\in\mathcal F,\,j\in A}c_{j,A}>0,
 \qquad c_+ =\max_{A\in\mathcal F,\,j\in A}c_{j,A}.
\]
For a fixed $s\in(0,1)$ choose
\[
 \varepsilon=\frac{s c_-}{2c_++s c_-}
\]
before choosing a boundary point. Let $\pi$ be a uniform rank
permutation and choose independent uniform angles $\theta_j$.
Use $d_j=\varepsilon^{\pi(j)-1}e^{\ii\theta_j}$, as in
\eqref{eq:submodular-directions}.

Fix $x\in\partial K$, put $S=\supp(x)$ and $Z_x=[n]\setminus S$,
and choose the assignments in \eqref{eq:weighted-parent}.
Assign each remaining zero coordinate arbitrarily to a member of
the nonempty set $S$. By \eqref{eq:submodular-order-probability},
the event $\pi(i(j))<\pi(j)$ for every $j\in Z_x$ has probability
at least $2^{-|Z_x|}$. On this event the first coordinate $j_0$
of each tight set belongs to $S$. Require also
$\cos(\theta_j-\arg x_j)\le-s$ for $j\in S$.
The right derivative at zero of a tight inequality's left side is
\begin{align*}
 &\sum_{j\in A\cap S}c_{j,A}\varepsilon^{\pi(j)-1}
                \cos(\theta_j-\arg x_j)
   +\sum_{j\in A\cap Z_x}c_{j,A}\varepsilon^{\pi(j)-1}\\
 &\hspace{12mm}\le\varepsilon^{\pi(j_0)-1}
       \left(-s c_-+c_+\frac{\varepsilon}{1-\varepsilon}\right)<0.
\end{align*}
The final inequality follows from
$c_+\varepsilon/(1-\varepsilon)=s c_-/2$.
All tight inequalities become strict for sufficiently small positive
displacement. The other inequalities remain strict by continuity,
and finiteness gives a common positive step into the interior.
This includes zero coordinates and nonsmooth boundary points.

The order and angular events are independent. Thus the same
distribution illuminates every boundary point with probability at least
\[
 2^{-|Z_x|}\left(\frac{\arccos s}{\pi}\right)^{|S|}
 \ge2^{-n}\left(\frac{2\arccos s}{\pi}\right)^n.
\]
Scaling by the reciprocal and taking the infimum as $s\downarrow0$
proves the fractional bound. This uses a different measure for each
$s$ and does not claim illumination by a limiting measure.

For the ordinary bound, fix
$\varepsilon=c_-/(32n c_+)$, and again choose random orders and angles.
We find a finite family serving every nonempty support $S$, every
assignment $i:[n]\setminus S\to S$, and every vector of grid angles
\[
 (\alpha_j)_{j\in S}\in
 \left\{\frac{2\pi k}{m_n}:k=0,\ldots,m_n-1\right\}^{S}.
\]
There are at most $(n+1)^n$ choices of support and assignment: encode
a member of $S$ by zero and every other coordinate by its assigned
member of $S$. There are at most $m_n^n$ grid vectors per choice.
For one such choice, a random direction meets the order event and
$\cos(\theta_j-\alpha_j)\le-1/(4n)$ on $S$ with probability at least
\[
 2^{-(n-|S|)}\left(\frac{\arccos(1/(4n))}{\pi}\right)^{|S|}
 \ge2^{-n}\left(1-\frac1{4n}\right)^n
 \ge\frac34\,2^{-n}.
\]
Here $\arcsin u\le\pi u/2$ on $[0,1]$, and the last inequality
is Bernoulli's inequality. Let $M$ be the right side of
\eqref{eq:weighted-ordinary}, and choose $M$ independent directions.
The probability that at least one assignment-grid pair is unserved
is at most
\[
 ((n+1)m_n)^n\exp\left(-\frac34\,2^{-n}M\right)
 \le e^{-1}<1.
\]
Fix a successful family before choosing $x\in\partial K$.
For that point choose its assignments as above and the nearest grid
angles. Their circular distance from $\arg x_j$ is at most
$\pi/m_n\le1/(16n)$. Since cosine is $1$-Lipschitz, a serving
direction satisfies
\[
 \cos(\theta_j-\arg x_j)
 \le-\frac1{4n}+\frac1{16n}<-\frac1{8n}\qquad(j\in S).
\]
Also, since $c_-\le c_+$,
\[
 c_+\frac{\varepsilon}{1-\varepsilon}
 \le\frac{c_-}{32n-1}<\frac{c_-}{8n}.
\]
The derivative estimate therefore makes this direction illuminate
$x$, proving \eqref{eq:weighted-ordinary}.

For the sharper asymptotic estimate, put $c_n=\log(n+1)$ and
$\widetilde m_n=\lceil4\pi c_n n\rceil$. For sufficiently large
$n$, use grid threshold $1/(c_n n)$, grid size
$\widetilde m_n$, and ratio $\varepsilon=c_-/(4c_n n c_+)$.
The same counting argument has at most
$((n+1)\widetilde m_n)^n$ pairs and success probability at least
$(1-1/c_n)2^{-n}$ for each pair. It gives a family of size
\[
 \left\lceil\frac{2^n}{1-1/c_n}
       \left[n\log\bigl((n+1)\widetilde m_n\bigr)+1\right]\right\rceil
 =(2+o(1))n\log n\,2^n.
\]
The grid error is at most $1/(4c_n n)$, leaving an inward cosine
of magnitude at least $3/(4c_n n)$. The weighted suffix satisfies
\[
 c_+\frac{\varepsilon}{1-\varepsilon}
 \le\frac{c_-}{4c_n n-1}<\frac{c_-}{2c_n n}
\]
for sufficiently large $n$. Strict negativity of the derivative
again proves illumination. The counts are independent of the
coefficients, but the direction magnitudes may depend on them.

Finally suppose that $\mathcal F$ is laminar. Fix a boundary point
and a zero coordinate $j$ belonging to a tight set. Choose the
smallest tight set $A_j$ containing $j$. All sets containing $j$
form a chain, so $A_j$ is contained in every tight set containing
$j$. Since $b_{A_j}>0$, tightness implies $A_j\cap S\ne\varnothing$.
Any $i(j)\in A_j\cap S$ satisfies \eqref{eq:weighted-parent},
completing the proof.
\end{proof}

\section{A proposed fractional-equality class}\label{sec:fractional-candidate}

The equality cases in Corollaries~\ref{cor:hanner-equality}
and~\ref{cor:graph-equality} are products of discs and copies of
$B=\{(z,w):|z|+|w|\le1\}$. For general normalized unconditional
bodies, the planar equality criterion in the companion
manuscript~\cite{Unconditional} motivates a larger proposed class.
That source is an unpublished working draft, and its planar theorem
is used here only as motivation.
For $0<a,b\le1$, define
\[
 L(a,b)=\{(z,w)\in\C^2:|z|+a|w|\le1,\ b|z|+|w|\le1\}.
\]

\begin{conjecture}\label{conj:fractional-equality}
Let $K\subset\C^n$ be a normalized complex $1$-unconditional convex
body. Then $\ill^*(K)=2^n$ if and only if, after a coordinate
permutation, there are integers $p,r\ge0$ with $p+2r=n$ and
$a_j,b_j\in(0,1]$ satisfying $a_jb_j\ge1/2$ for $j\in[r]$, such that
\begin{equation}\label{eq:fractional-candidate-class}
 \mathbb D^p\times B^r\ \subseteq K\ \subseteq
 \mathbb D^p\times\prod_{j\in[r]}L(a_j,b_j).
\end{equation}
Factors with exponent zero are omitted.
\end{conjecture}

For $r=0$ the two bounds coincide with $\mathbb D^n$.
Taking $a_j=b_j=1$ makes $L(a_j,b_j)=B$, so the Hanner equality
cases are included. The planar classification is proved in
\cite[Section 7]{Unconditional}; the conjecture above in higher
dimensions is not a consequence of the results of this paper.
For arbitrary bodies between the two displayed bounds, the upper
estimate $\ill^*(K)\le2^n$ remains unproved. The converse assertion
that every equality body has this form is also open.
Neither assertion is used in the preceding proofs.


\begin{thebibliography}{13}
\bibitem{BB}
E.~D.~Baladze and V.~G.~Boltyanski,
\emph{Illumination of direct sums of two convex figures},
Beitr. Algebra Geom. \textbf{47} (2006), no.~2, 345--350.
\href{https://ftp.gwdg.de/pub/misc/EMIS/journals/BAG/vol.47/no.2/b47h2bal.pdf}{Full text}.

\bibitem{BM}
V.~Boltyanski and H.~Martini,
\emph{Illumination of direct vector sums of convex bodies},
Studia Sci. Math. Hungar. \textbf{44} (2007), no.~3, 367--376.
\href{https://doi.org/10.1556/SScMath.44.2007.3.6}{doi:10.1556/SScMath.44.2007.3.6}.

\bibitem{Chvatal}
V.~Chv\'atal,
\emph{On certain polytopes associated with graphs},
J. Combin. Theory Ser. B \textbf{18} (1975), no.~2, 138--154.
\href{https://doi.org/10.1016/0095-8956(75)90041-6}{doi:10.1016/0095-8956(75)90041-6}.

\bibitem{DG}
L.~Danzer and B.~Gr\"unbaum,
\emph{\"Uber zwei Probleme bez\"uglich konvexer K\"orper
von P.~Erd\H{o}s und von V.~L.~Klee},
Math. Z. \textbf{79} (1962), 95--99.
\href{https://doi.org/10.1007/BF01193107}{doi:10.1007/BF01193107}.

\bibitem{Edmonds}
J.~Edmonds,
\emph{Submodular functions, matroids, and certain polyhedra},
in \emph{Combinatorial Structures and Their Applications}
(Proc. Calgary Internat. Conf., 1969), Gordon and Breach,
New York, 1970, 69--87.
Reprinted in \emph{Combinatorial Optimization---Eureka, You Shrink!},
Lecture Notes in Comput. Sci. \textbf{2570}, Springer, 2003, 11--26.
\href{https://doi.org/10.1007/3-540-36478-1_2}{doi:10.1007/3-540-36478-1\_2}
(reprint).

\bibitem{Hanner}
O.~Hanner,
\emph{Intersections of translates of convex bodies},
Math. Scand. \textbf{4} (1956), 65--87.
\href{https://doi.org/10.7146/math.scand.a-10456}{doi:10.7146/math.scand.a-10456}.

\bibitem{Kim}
J.~Kim,
\emph{Minimal volume product near Hanner polytopes},
J. Funct. Anal. \textbf{266} (2014), no.~4, 2360--2402.
\href{https://doi.org/10.1016/j.jfa.2013.08.008}{doi:10.1016/j.jfa.2013.08.008}.
\href{https://arxiv.org/abs/1212.2544}{arXiv:1212.2544}.

\bibitem{KOS}
F.~Kohl, M.~Olsen, and R.~Sanyal,
\emph{Unconditional reflexive polytopes},
Discrete Comput. Geom. \textbf{64} (2020), 427--452.
\href{https://doi.org/10.1007/s00454-020-00199-8}{doi:10.1007/s00454-020-00199-8}.

\bibitem{Lovasz}
L.~Lov\'asz,
\emph{On the ratio of optimal integral and fractional covers},
Discrete Math. \textbf{13} (1975), no.~4, 383--390.
\href{https://doi.org/10.1016/0012-365X(75)90058-8}{doi:10.1016/0012-365X(75)90058-8}.

\bibitem{Naszodi}
M.~Nasz\'odi,
\emph{Fractional illumination of convex bodies},
Contrib. Discrete Math. \textbf{4} (2009), no.~2, 83--88.
\href{https://doi.org/10.55016/ojs/cdm.v4i2.62022}{doi:10.55016/ojs/cdm.v4i2.62022}.

\bibitem{Reisner}
S.~Reisner,
\emph{Certain Banach spaces associated with graphs and CL-spaces
with 1-unconditional bases},
J. London Math. Soc. (2) \textbf{43} (1991), no.~1, 137--148.
\href{https://doi.org/10.1112/jlms/s2-43.1.137}{doi:10.1112/jlms/s2-43.1.137}.

\bibitem{RSS}
L.~Rotem, A.~Schejter, and B.~A.~Slomka,
\emph{The complex Illumination problem},
Combinatorica \textbf{46}, article 3 (2026).
\href{https://doi.org/10.1007/s00493-025-00195-7}{doi:10.1007/s00493-025-00195-7}.
\href{https://arxiv.org/abs/2410.12021}{arXiv:2410.12021}.
\bibitem{Unconditional}
\emph{Illumination of complex $1$-unconditional convex bodies},
unpublished companion working manuscript, version of 25 October 2026,
Section~7, ``Fractional illumination in two complex dimensions.''
\end{thebibliography}
\end{document}